\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\one}{\mathbf 1}

\newcommand{\Var}{\operatorname{Var}}

\title{Normal Approximation for Marked Tsetlin Libraries\\and Shelves of Rubik's Cubes}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{2 January 2027}
\hypersetup{pdftitle={Normal Approximation for Marked Tsetlin Libraries and Shelves of Rubik's Cubes},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
A move-to-front library carries a Markov chain on each book. We give an $O(m^{-1/2})$ Berry--Esseen bound for the log likelihood of the observed order and marks in a slow relaxation regime with $m$ equally popular books. The bound holds under both laws, with Poisson requests or a fixed count, and permits a hidden part of each mark. The variance parameter retains the full finite-time mark response. Averaging over unknown ages cancels the linear term of a product expansion. Deforming the ordered last-request integral gives a quantitative comparison of the two time conventions. An application concerns a library of Rubik's Cubes with separate face memories.
\end{abstract}

\section{The observation}
In the Tsetlin library, a requested book moves to the front of the shelf. For the unmarked model and its Luce stationary distribution see \cite{cdk}. The order records the relative ages of the last requests. When each request also changes a mark, that order contains information about how far each mark has relaxed. A product calculation with the ages revealed would concern a different observation. We control the error in replacing the unknown ages by rank-dependent factors.

Nakagawa and Nakano \cite[p.~138]{nn} study color replacement in a Tsetlin library and explicitly describe an alternative with additive color increments. Colored top-to-random shuffles and their cutoff profiles are studied in \cite{nss,feng}. The marks alone form a product chain of the kind studied in \cite{ck}. Our result concerns the joint likelihood of order and visible marks when repeated requests gradually relax a hidden chain.

Start with $m$ distinct books in a specified order. Each receives an independent Poisson process of requests of rate one. On a request move its book to the front and update that book's mark by a fixed finite irreducible aperiodic stochastic matrix $K$. Initial marks are independent with common law $\nu$. The observer sees the shelf and a fixed function of each mark. Write $\pi$ for the projection of the stationary law, dropping unused states. The reference $\Pi$ is uniform order and independent $\pi$ marks. In discrete time each request selects a uniform book. Both models preserve the reference when started with the full stationary marks.

For a measure $\xi$ let $\bar\xi$ denote its projection. With pointwise division define
\begin{equation}\label{response}
 g_z=\overline{\nu K\exp(z(K-I))}/\pi-1,\quad
 V=V_m(t)=m e^{-t}\int_0^t e^v\|g_v\|_{L^2(\pi)}^2\,dv .
\end{equation}
For a book last requested at time $v$, there were Poisson$(v)$ preceding updates, explaining the factor $K$ and the exponential. Let $L$ be the density relative to $\Pi$ of the actual observation, either at time $t$ or after $n=\lfloor mt\rfloor$ requests. Use $\log 0=-\infty$.

\begin{theorem}\label{be}
Suppose for some $0<\gamma<1/4$ that
\[
 \sup_{|z-v|\le1}\|g_z\|_\infty\le C e^{-\gamma v}\quad(v\ge0),
 \qquad t=\frac{\log m+O(1)}{2\gamma},\qquad V\ge c>0 .
\]
Let $\Phi$ be the standard normal distribution function. Then for either time convention and $b=0,1$,
\[
 \sup_{u\in\mathbb R}
 \left|\PP_{L^b\Pi}\{\log L\le u\}
     -\Phi\left(\frac{u-(b-\tfrac12)V}{\sqrt V}\right)\right|=O(m^{-1/2}),
\]
where $L^0=1$. In particular
\begin{equation}\label{profile}
 \|L\Pi-\Pi\|_{\TV}=2\Phi(\sqrt V/2)-1+O(m^{-1/2}).
\end{equation}
\end{theorem}
The constants can depend on the fixed chain, observation, initial law and displayed bounds. The broader mixing regimes are discussed in \cite{library}. We prove the profile and its error bound here. The key cancellation comes from replacing each unknown age response by its rank-wise mean before multiplying. Here the likelihood includes the dependence created by observing ranks without ages. The restriction on $\gamma$ is sufficient for the proof. We make no claim of necessity.

\section{Replacing hidden ages by independent factors}
Use stationary ages given by independent unit exponentials sorted in decreasing order $S_1\ge\cdots\ge S_m$, indexed from the back. Their labeling is uniform independent of the values. If all ages are below $t$, these are the actual ages since the last requests in $(0,t)$, and the original order is immaterial. Assign equilibrium marks to omitted requests in this auxiliary experiment. More precisely define
\[
 U_j=g_{t-S_j}\one_{\{S_j<t\}},\qquad
 u_j=\E U_j,\qquad
 P(w)=\prod_{j=1}^m(1+w_j(X_j)),
\]
where $X_j$ is the mark in position $j$ from the back under $\Pi$. The auxiliary density $\E P(U)$ differs from the true Poisson density in $L^1(\Pi)$ by at most $2m e^{-t}$. The $U_j$ are random functions, centered under $\pi$ individually. Write $\|w\|^2=\sum_j\|w_j\|_\infty^2$ and $\eta=e^{-\gamma t}m^\gamma$.

\begin{lemma}\label{rank}
For every fixed $p\ge2$,
\[
 \|\E P(U)-P(u)\|_{L^p(\Pi)}=O_p(\eta^2),
 \qquad
 \sum_j\|u_j\|_2^2=V+O(\eta^2),\qquad
 \sum_j\|u_j\|_\infty^3=O(m^{-1/2}).
\]
Here and below the subscript on an $O$ constant indicates dependence on the exponent $p$.
\end{lemma}
\begin{proof}
The sorted ages have the joint spacing representation $S_j=\sum_{k=j}^m E_k/k$ for independent unit exponentials $E_k$, by memorylessness. Put $s_j=\log(m/j)$. We have
\begin{equation}\label{age}
 \big(\E |e^{\gamma S_j}-e^{\gamma s_j}|^4\big)^{1/4}
       \le C(m/j)^\gamma j^{-1/2}.
\end{equation}
For bounded $j$ this follows from $\E e^{a S_j}=\prod_{k=j}^m(1-a/k)^{-1}\le C_a(m/j)^a$ for fixed $0<a<j$ bounded away from $j$. Here $4\gamma<1$. For $j\ge3$ use the same bound with $8\gamma$ and Cauchy--Schwarz on the mean value inequality. The eighth centered moment of $S_j$ is $O(j^{-4})$, since in the expansion each index occurs at least twice and $\sum_{k\ge j}k^{-r}=O(j^{1-r})$ for $r\ge2$. Also $|\E S_j-s_j|=O(1/j)$.

The complex bound in Theorem~\ref{be} bounds the derivative on the real ray. Thus $\|U_j-g_{t-s_j}\|_\infty\le C e^{-\gamma t}|e^{\gamma S_j}-e^{\gamma s_j}|$ for $S_j<t$. It holds also for $S_j\ge t$ for large $m$, since $t-s_j\to\infty$ uniformly. By \eqref{age} and the triangle inequality in $L^2$ for the sum of squares,
\[
 (\E\|U-u\|^4)^{1/2}\le C\eta^2\sum_{j\ge1}j^{-1-2\gamma}
       =O(\eta^2).
\]
Moreover $\E\exp(A\|U\|^2)=O_A(1)$ for every fixed $A$. Before sorting, the squared bounds are independent and uniformly bounded, with total expectation at most $C m e^{-2\gamma t}\int_0^t e^{(2\gamma-1)s}\,ds=O(1)$. Use the chord bound on the exponential on that fixed interval. This gives $\|u\|=O(1)$, and the variance identity with $\E\sum_j\|U_j\|_2^2=V$ gives the second claim. Jensen's inequality and the same integral with $3\gamma<1$ give the third claim.

For complex centered vectors $w$, independence gives
$\|P(w)\|_{L^p(\Pi)}\le\exp(C_p\|w\|^2)$. For a coordinate with small sup norm, Taylor expansion and centering give $\E_\pi|1+w_j|^p\le1+C_p\|w_j\|_\infty^2$. Otherwise use $1+\|w_j\|_\infty\le\exp(C\|w_j\|_\infty^2)$ away from zero. On the line from $u$ to $U$, Cauchy's formula on a circle of radius $1/\|U-u\|$ in the line parameter bounds the second derivative in $L^p$ by
\[
 C_p\|U-u\|^2\exp(C_p(1+\|U\|^2)).
\]
Indeed on that circle the vector argument has norm at most $\|u\|+\|U\|+1$. The derivative is zero for zero direction. The first derivative at $u$ has mean zero on averaging over ages. Integrate the second derivative and use Cauchy--Schwarz with the preceding fourth moment and exponential bounds.
\end{proof}

\section{A fixed number of requests}
We compare the subprobabilities on which all books were requested, keeping their densities unnormalized. The probability of the excluded event is at most $m e^{-t}$ or $m(1-1/m)^n$, both $O(m e^{-t})$. For a complex endpoint $z$ set
\begin{equation}\label{contour}
 F(z)=m!\int_{0<s_m<\cdots<s_1<z}
 \prod_{j=1}^m e^{-s_j}(1+g_{z-s_j}(X_j))\,ds_1\cdots ds_m.
\end{equation}
The order here means order along the path from zero to $z$. Iterated integrals are path independent since the factors and their successive primitives are entire. At real time $t$ this is the all-requested density, by the independent last-request formula. To see the normalization, the joint age density for one specified labeling on the ordered region is $\prod_j e^{-s_j}$. Dividing by the reference mass $1/m!$ of this labeling produces the factorial, and dividing each last-request mark law by $\pi$ produces its likelihood factor. In particular $F(t)$ differs from $\E P(U)$ in $L^1$ by at most $m e^{-t}$.

\begin{lemma}\label{fixed}
The all-requested density $F_n$ at fixed count $n$ satisfies
\[
 \|F_n-F(t)\|_{L^p(\Pi)}=O_p(t/m+m e^{-t})
\]
for every fixed $p\ge2$.
\end{lemma}
\begin{proof}
Conditioning on the total number of requests gives
$e^{mz} F(z)=\sum_{k\ge0}(mz)^k F_k/k!$. Consequently $F_n$ is the integral over $[-\pi,\pi]$ of
\begin{equation}\label{arc}
 \frac{e^{mt(e^{i\theta}-1)-in\theta} F(te^{i\theta})}
      {2\pi\,\PP(\mathrm{Pois}(mt)=n)}\,d\theta .
\end{equation}
The denominator is of order $(mt)^{-1/2}$ by Stirling's formula.

On $|\theta|\le1/(4t)$ write $z=t+\zeta=te^{i\theta}$ and take the path first to $t$ on the real line, then straight to $z$. The part with every variable on the first segment is
\[
 B(\zeta)=\E\left[\one_{\{S_1<t\}}\prod_j(1+g_{t-S_j+\zeta}(X_j))\right].
\]
Its $L^p$ norm is bounded uniformly for $|\zeta|\le1/2$ by the product estimate and exponential moment argument of Lemma~\ref{rank}. Terms with $l\ge1$ variables on the added segment have norm at most
$C_p\binom ml(C e^{-t}|\zeta|)^l$. Indeed on that segment $z-s$ has modulus at most $1/4$, and the remaining ordered integral, normalized by $(m-l)!$, satisfies the same bound as $B$. Hence
\[
 F(z)=F(t)+\zeta B'(0)+O_{L^p}(|\zeta|^2+m e^{-t}|\zeta|).
\]
In \eqref{arc} the absolute scalar weight has integral $O(1)$ and the integral with $|\zeta|^2$ is $O(t/m)$ by Gaussian decay. Over the full circle the constant and linear terms integrate exactly to $F(t)$ and $(n/m-t)B'(0)$ respectively, the latter of order $1/m$. Their omitted tails are exponentially small in $m/t$.

For completeness, on the remaining arcs return to the straight path $s=e^{i\theta}a$. Incorporate the absolute scalar numerator in \eqref{arc} into the product. Dropping the ordering after bounding each factor by the same function shows that the supremum norm is bounded by the $m$th power of
\[
 \int_0^t e^{-a} \left\|
 \overline{\nu K\exp((t-a)(e^{i\theta}K-I))}/\pi\right\|_\infty\,da .
\]
For $|\theta|\ge\theta_0>0$ all eigenvalues of $e^{i\theta}K-I$ have real parts uniformly negative by aperiodicity and irreducibility. The integral is $O(e^{-ct})$ for some $c>0$ by a fixed Jordan decomposition. For $1/(4t)\le|\theta|\le\theta_0$ split off the stationary eigenprojection. Its contribution is bounded by
$e^{-t(1-\cos\theta)}/\cos\theta$ for $\theta_0$ small, and the remaining integral is $O(e^{-ct})$ uniformly. Since $t(1-\cos\theta)\ge c'/t$ and $-\log\cos\theta=O(\theta^2)$, the sum is at most $1-c''/t$ for large $t$. This proves the required tail estimate and the lemma.
\end{proof}

\section{Proof of Theorem~\ref{be}}
Write $P_0=P(u)$. Since $\|u_j\|_\infty\le C\eta j^{-\gamma}=o(1)$ uniformly, its logarithm is finite for large $m$. Under $\Pi$ the summands $\log(1+u_j(X_j))$ are independent. They are also independent under $P_0\Pi$ with individual laws tilted by $1+u_j$. Under $P_0^b\Pi$, Taylor expansion and Lemma~\ref{rank} give
\begin{align*}
 \E\log P_0&=(b-\tfrac12)V+O(m^{-1/2}),\\
 \Var\log P_0&=V+O(m^{-1/2}).
\end{align*}
Indeed the terms of degree at least three cost $O(m^{-1/2})$ in sum, as do the squares of the individual means. The summed third absolute centered moments have the same bound. Here $\eta^2=O(m^{-1+2\gamma})=o(m^{-1/2})$. The classical independent-summand Berry--Esseen inequality \cite[Eq.~(1.2)]{bobkov} gives the asserted Kolmogorov rate for $\log P_0$ under these laws. Replacing its mean and variance by the displayed main terms costs $O(m^{-1/2})$ since $V$ is bounded above and away from zero.

It remains to control the observable likelihood itself. Lemmas~\ref{rank} and \ref{fixed} and the missing-book bounds give a decomposition
\[
 L-P_0=R+H,\qquad
 \|R\|_p=O_p(m^{-1+2\gamma}+t/m+m e^{-t}),\qquad
 \|H\|_1=O(m e^{-t}).
\]
All norms here are under $\Pi$. Both exponents $1-2\gamma>1/2$ and $1/(2\gamma)-1>1$ are strict. Thus for some $\epsilon>0$, by taking $p$ sufficiently large,
\[
 \Pi(|L-P_0|>m^{-1/2})=O(m^{-1/2-\epsilon}).
\]
By H\"older's inequality this event has probability $O(m^{-1/2})$ also under $P_0\Pi$, since $P_0$ has every fixed moment bounded. Moreover $\|L-P_0\|_1=O(m^{-1/2})$, allowing replacement of the alternative measure by $P_0\Pi$ for any event.

For any threshold $e^u$, disagreement now costs at most these errors plus the probability for $P_0$ of an interval of length $2m^{-1/2}$. The two approximating lognormal densities are uniformly bounded on the entire positive axis since $V$ stays in a compact subset of $(0,\infty)$. The interval probability is therefore $O(m^{-1/2})$ by the already proved approximation. This proves the theorem, including possible zero values of $L$. Subtraction of the two distribution functions at $u=0$ gives \eqref{profile}.

\section{A shelf of optimized cubes}
All cubes start solved. Each request makes one turn of the chosen cube. Each book has its own memory of the preceding face, initially independent and uniform. Given that face choose the opposite with probability $r$ and each adjacent face with probability $(1-r)/4$. Use a uniform nonidentity power and record the new face. The observer sees the order and the cubes. For the optimum of \cite{memory} put
\[
 44x^4-100x^3+43x^2+10x-1=0,\quad .8548<x<.8549,\quad
 r=(2x^2-x-1)/(4x-6).
\]
Let $C_*$ be the scalar leading residue multiplier in \cite[Corollary 6]{memory}, approximately $1.0433617$. The full transition is irreducible and aperiodic by positivity of the uniform stationary law, simplicity of eigenvalue one and the strict spectral bound on its complement. The projected density after $k$ requests from the solved cube is
\[
 1+C_* x^k F+O(y^k),\qquad 0<y<x,\qquad \|F\|_2^2=24,
\]
by the projection and residue calculations in \cite[Section 3]{memory}. More explicitly, $F$ is the sum over the twelve edges of the inner product of the initial and current sticker-axis differences, using unit coordinate vectors. Its squared norm is 24 by orthogonality of the edge contrasts. The change from a scheduled face to a previous face uses $DQ$ in place of $QD$ for densities. These have the same spectrum, including multiplicities, by the determinant identity for products. Averaging over one plus a Poisson count gives
\[
 g_v=C_*x e^{-(1-x)v}F+O(e^{-(1-y)v}).
\]
The same remainder estimate holds for $|z-v|\le1$ by bounding the absolute Poisson series with $e^{-\Re z}e^{y|z|}$. Thus $\gamma=1-x\simeq .145197$ satisfies Theorem~\ref{be}. At $t=(\log m+s)/(2\gamma)$ with bounded $s$ we have
\[
 V_m(t)=24 C_*^2\,\frac{x^2}{2x-1} e^{-s}+o(1)
          \simeq 26.90269 e^{-s}+o(1).
\]
This gives a Berry--Esseen theorem for the actual observable likelihood of the cube library in either time convention. The rate in Theorem~\ref{be} uses \eqref{response}. The displayed limiting equivalent alone does not justify an $O(m^{-1/2})$ error after replacing $V_m(t)$ by its limit. Nor does the library limit describe a single cube at a prescribed move count.

\paragraph{Finite check.}
For a two-state mark with probability $9/10$ of staying at each update and initial state zero, \texttt{rank\_check.py} compares the coefficients of the ordered integral with direct transitions keeping a visited set. For one through four books, counts zero through sixteen, every order and all mark vectors, the 7514 all-requested subprobabilities agree as rationals.

A second check uses four hidden states with transition $K=.9I+.1C$, where $C$ advances around a directed four-cycle. Only the half of the cycle containing the mark is visible. The following recursion gives an independent way to compute the all-requested probabilities. For a specified order from front to back and specified observations $x_1,\ldots,x_m$, let $A_n(x)$ be their joint all-requested probability multiplied by $m^n$. Then
\[
 A_n(x)=\sum_{k=1}^n\binom{n-1}{k-1}
 \overline{\nu K^k}(x_1) A_{n-k}(x_2,\ldots,x_m)
\]
with $A_n(\varnothing)=\one_{\{n=0\}}$ and $A_0(x)=0$ for nonempty $x$. The front book has the last request and its other $k-1$ requests occupy arbitrary earlier positions. Alternatively, in \eqref{contour} substitute $v=z-s$, multiply by $e^{mz}\prod_j\pi(x_j)/m!$, then differentiate the resulting ordered integral in its upper endpoint. The outer factor is $\overline{\nu K\exp(zK)}(x_1)$ with $x_1$ now indexed from the front. Coefficient comparison gives the same recursion. With all initial states zero, \texttt{hidden.py} checks 5746 probabilities through twelve requests on up to four books against direct updates with a visited set.

\noindent The \href{https://github.com/long-mathematics/rubiks-cube-analysis/tree/bac637534cd976be137ee0a16e45a917c99992ff/checks/ranks}{verification files} are archived with the paper.

\paragraph{Acknowledgment of AI assistance.}
OpenAI Codex developed the arguments, wrote the exact check and drafted the manuscript.
A second pass with Codex checked the arguments and computations and revised the text.
\begingroup\small\raggedright

\endgroup
\end{document}